\documentclass[11pt]{amsart}
\input{glyphtounicode}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Resolution of the Golden-Window Conjecture and Related
Results on beta-Transformations with a Hole and on the Trinity-Infinity Series II
Game},pdfauthor={Takuya Nemoto},pdfsubject={CC BY 4.0}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{thmC}{Theorem C}
\newtheorem*{thmD}{Theorem D}
\newtheorem*{thmE}{Theorem E (conditional)}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}

\newcommand{\dimH}{\dim_{\mathrm H}}
\newcommand{\dimB}{\dim_{\mathrm B}}
\newcommand{\lex}{\preccurlyeq}
\providecommand{\doi}[1]{DOI \href{https://doi.org/#1}{\nolinkurl{#1}}}

\title[Resolution of the golden-window conjecture]{Resolution of the Golden-Window Conjecture and Related Results on $\beta$-Transformations with a Hole and
on the Trinity-Infinity Series~II Game}
\author{Takuya Nemoto}
\urladdr{https://orcid.org/0009-0000-1406-0547}
\date{18 November 2026; revised 21 December 2026}
\subjclass[2020]{37E05, 28A80, 11A63, 91A20}
\keywords{beta-transformation, open dynamical system, survivor set, Hausdorff
dimension, repeated game, subgame-perfect equilibrium, golden ratio}

\begin{document}

\begin{abstract}
In a three-player repeated game with discount factor $\delta$, the set $T_\delta$ of pure-strategy equilibrium payoffs on one edge of the feasible set was conjectured (Figshare, DOI 10.6084/m9.figshare.34419198) to have Lebesgue measure zero and a dimension in $(0,1)$ that is continuous, non-decreasing, and runs from $0$ to $1$ across the window $1/\varphi<\delta<2/3$. We record that the set is comparable with the survivor set $K$ of the greedy $\beta$-transformation, $\beta=1/\delta$, with the hole $(t(\beta),1)$, $t(\beta)=(2-\beta)/(\beta-1)$, where $K=\delta S$ and $S$ is the survivor set in the game coordinate, as in Section 2.2: it contains the scaled copy $1-(1-\delta)K$ and is contained in the union of that copy with the copy $\delta-(1-\delta)K$, so it has the same Lebesgue-null status and the same dimensions as $K$. For $K$, measure zero, the dimension formula $\sum_{n\in A_\delta}\delta^{ns}=1$ and the bound $\dim<1$ are then special cases of a theorem of Lu, Steiner and Zou; we give elementary proofs and credit them. Along this curve, where base and hole move together, we prove that the dimension is continuous and strictly increasing with limits $0$ and $1$; we find its exact rate at both ends, $\dim\sim W(L/\log\varphi)/L$ with $L=\log(1/(\delta-1/\varphi))$ and $1-\dim\sim C\,(2/3-\delta)$ with an explicit $C=11.4760\ldots$; we show that the entropy is a devil's staircase whose plateaus are exactly the parameter intervals with a fixed finite return set; and we explain why the golden ratio appears twice. We extend the reduction to exposed edges of linear dilemmas and obtain closed-form windows. Conditionally on a published continuity theorem of Lu, Steiner and Zou, we show that $(\beta,t)\mapsto\dim_H K_\beta(t)$ for the hole at $0$ is jointly continuous for $\beta\in(1,2]$, a question left open by Allaart and Kong. Finally, we give a symbolic proof of an entropy identity for lexicographic shifts on any finite alphabet, a map-level form of which is due to Oliveira, and use it for the entropy of $K_\beta(t)$ for $\beta>2$ when $t\in U\cap(0,1)$, where $U$ is the bifurcation set, and $t$ is not $\beta$-rational. In a separate part, we check the claims of the three Trinity-Infinity papers one by one and treat the Series~II game exhaustively where a proof was found: the exact equilibrium set on the face containing the printed example $(2,4,2)$, the exact set of payoffs that are never sustainable, a payoff-gap bound $|v_i-v_j|\le2\delta$, and the whole equilibrium set for $\frac12\le\delta\le1/\sqrt2$ (proved for all $\delta$ in that range in one direction, and by an exact computer-assisted certificate at nine values in the other); we also give the sharp convergence rates of the operator and, for its golden switching example, an explicit convergence bound with an elementary proof, complementing a classification due to Protasov. Tables separate what is known, what was not found in the texts read, and what is conditional.
\end{abstract}

\maketitle

\section{Introduction}

The preprint \cite{v1} (Figshare, 13 October 2026) studied a three-player
repeated game and found a window of discount factors, $1/\varphi<\delta<2/3$ with
$\varphi$ the golden ratio, in which the pure-strategy equilibrium payoffs on one
edge form a fractal. It stated the \emph{golden-window conjecture}: (a) in the
window the set has Lebesgue measure zero; (b) its Hausdorff dimension is below
$1$, continuous and non-decreasing in $\delta$, and runs from $0$ to $1$ across
the window. That preprint is frozen and keeps the statements as conjectures. The
present paper is a separate record. It resolves the conjecture and adds results
on the underlying open dynamical system.

The key observation is not new mathematics. After a change of variables, the
game's set is compared with the survivor set $K$ of the greedy $\beta$-transformation $y\mapsto\beta y \bmod 1$, $\beta=1/\delta$, with the hole
$(t(\beta),1)$, $t(\beta)=(2-\beta)/(\beta-1)$, where $K=\delta S$ and $S$ is the
survivor set in the game coordinate, as in Section 2.2. The comparison is weak
but enough for measure and dimension: the game's set contains the scaled copy
$1-(1-\delta)K$ and is contained in the union of that copy with the copy
$\delta-(1-\delta)K$ (Section~\ref{sec:setting}). For a fixed hole,
survivor sets of this kind are well studied. Part (a) and the dimension formula
of part (b) are special cases of Lu, Steiner and Zou \cite[Theorem~1.2,
Proposition~2.5]{LSZ}. We give elementary proofs in Section~\ref{sec:resolution},
but the credit for these statements is theirs.

What we did not find in the texts read is the behaviour along the curve
$t=t(\beta)$, where base and hole move together. Theorem~\ref{thm:p9}(3) proves
strict monotonicity, continuity and the two end limits. Section~\ref{sec:new}
proves the exact end rates (Theorems A and B), the devil's-staircase structure of
the entropy (Theorem C), and a structural identity behind the two appearances of
$1/\varphi$ (Theorem D). Section~\ref{sec:general} extends the reduction to
exposed edges of repeated games and gives closed-form windows for linear
dilemmas. Section~\ref{sec:E} treats a question of Allaart and Kong on the hole
at $0$; the answer there is conditional on a published theorem whose proof we did
not verify line by line. Section~\ref{sec:symbolic} gives a symbolic entropy
identity for lexicographic shifts on any finite alphabet.
Section~\ref{sec:trinity} is a separate part on the Trinity-Infinity papers
\cite{SeriesI,SeriesII,SeriesIII}: it checks their printed claims and treats the
Series~II game, whose stage game is the $G_3$ of Section~\ref{sec:setting}.
Section~\ref{sec:status} lists, result by result, what is known, what was not
found, and what is conditional. Section~\ref{sec:lit} says how each source was
read.

``Not found in the texts read'' is the strongest novelty claim made here. The
literature search was limited (Section~\ref{sec:lit}), and parts of these results
may exist elsewhere.

\section{Setting and the reduction}\label{sec:setting}

\subsection{The game}
The stage game $G_3$ has three players who choose C or D. A player whose co-players include $k$ cooperators gets $k+1$ by playing C and $k+2$ by playing D.
All-D is the unique stage equilibrium; it gives every player $2$, which is also
every player's minmax payoff. The game is repeated with discount factor $\delta$,
perfect monitoring, pure strategies and no public randomization; payoffs are
normalised as $(1-\delta)\sum_t\delta^t u_t$. Reversion to all-D is then the
harshest punishment, and a path is a subgame-perfect equilibrium path exactly
when at every period every player's continuation value is at least $(1-\delta)
(\text{best one-period deviation payoff})+2\delta$ (\cite{v1}; see \cite{MS06}
for the textbook argument, not read here).

Let $T_\delta$ be the set of $t\in(0,1]$ such that $(2+t,4-t,2+t)$ is a pure-strategy equilibrium payoff. Such a path uses only $(C,C,C)$ and $(C,D,C)$. In
the variable $x=(3-w)/(1-\delta)$, where $w$ is player~1's continuation value,
the recursion is $x=a+\delta x'$ with $a\in\{0,1\}$ on $[0,X]$,
\[
X=\frac{2\delta-1}{\delta(1-\delta)}=\frac{1}{1-\delta}-\frac1\delta .
\]
Put $\beta=1/\delta$, $L=[0,\delta X]$, $R=[1,X]$ and $H=(\delta X,1)$. In the
window $1/\varphi<\delta<2/3$ we have $\delta X<1<X$, and
$\beta\in(3/2,\varphi)$. Define $T(x)=\beta x$ on $L$ and $T(x)=\beta(x-1)$ on
$R$. Then $T(L)=[0,X]$ and $T(R)=[0,\beta(X-1)]\subset[0,X]$. Because $\delta
X<1$, each point of $[0,X]$ has at most one admissible branch, and the survivor
set is
\[
S=\{x\in[0,X]: T^n x\in L\cup R \text{ for all } n\ge 0\}.
\]
The surviving continuation values form $W=3-(1-\delta)S$. A starting value is
$(1-\delta)u+\delta w'$ with $u\in\{2,3\}$ and $w'\in W$, and $t$ is that value
minus $2$; with $u=3$ every $w'\in W$ gives a point of $T_\delta$ \cite{note}.
Hence
\[
1-\delta(1-\delta)S\ \subset\ T_\delta\ \subset\ \bigl(1-\delta(1-\delta)S\bigr)\cup\bigl(\delta-\delta(1-\delta)S\bigr).
\]
This is a comparison, not an identification: $T_\delta$ is not claimed to equal
either copy or their union. It is enough to give $T_\delta$ and $S$ the same
Lebesgue-null status and the same Hausdorff and box dimensions.

\subsection{\texorpdfstring{The reduction to a $\beta$-transformation with a
hole}{The reduction to a beta-transformation with a hole}}
Write $y=\delta x$ and $t(\beta)=\delta X=(2-\beta)/(\beta-1)$; in the window
$t(\beta)<1$. Then
\[
S=\delta^{-1}K,\qquad K=\{y\in[0,1): T_\beta^n(y)\le t(\beta)\ \text{for all }
n\ge0\},
\]
where $T_\beta(y)=\beta y-\lfloor\beta y\rfloor$. So $S$ is a scaled copy of $K$,
the survivor set of $T_\beta$ with the hole $(t(\beta),1)$ at the right end. The
hole $(t/\beta,1/\beta)$, whose right end is the discontinuity, gives a survivor
set $K'$ that is close to $K$ but not equal to it. In the window
$t(\beta)>1/\beta$ and $t(\beta)+1>\beta$, so a point of $(t(\beta),1)$ has a
single preimage under $T_\beta$, and it lies in $(t/\beta,1/\beta)$. Hence
$K'\cap[0,t(\beta)]=K$ and
\[
K'=K\cup\Bigl\{\tfrac{z+1}{\beta}: z\in K,\ \beta t(\beta)-1<z<\beta-1\Bigr\}.
\]
$K'$ is $K$ together with an affine copy of a part of $K$, so the two have the
same Lebesgue-null status and the same Hausdorff and box dimensions. Everything
below concerns $K$ and $S$. In the digit coding the itinerary set is, up to a
countable set, $\{u:\sigma^n u\lex w\ \forall n\}$, where $w$ is the quasi-greedy
expansion of $t(\beta)$. A numerical check on $50{,}000$ random points at each of
six values of $\delta$ found no disagreement between the game recursion and this
criterion (Section~\ref{sec:numerics}).

\subsection{The forced path}
Every cylinder of $T$ has an image of the form $[0,b]$ (proof of
Theorem~\ref{thm:p8}). From the full state $[0,X]$ define $s_0=X$ and
\[
s_{k+1}=\begin{cases}\beta(s_k-1)& s_k\ge1 \ (\text{digit } d_k=1),\\ \beta s_k &
s_k<\delta X\ (\text{digit } d_k=0),\end{cases}
\]
stopping when $s_k\in[\delta X,1)$. Put $A_\delta=\{k+1:s_k\ge\delta X\}$,
$G_\delta(z)=\sum_{n\in A_\delta}z^n$, let $z^*(\delta)$ be the root of
$G_\delta=1$ in $(0,1)$, $h(\delta)=-\log z^*$, and $n^*=\max A_\delta$
($n^*=\infty$ if the path never stops). Two facts are used throughout: (F1)
$d_0=1$, $d_1=0$; (F2) $s_k<X$ for $k\ge1$.

\section{Resolution of the conjecture (known results, elementary
proofs)}\label{sec:resolution}

The two statements in this section answer the golden-window conjecture. Their
core is not new: Theorem~\ref{thm:p8} and the formula and bound in
Theorem~\ref{thm:p9} are special cases of Lu, Steiner and Zou \cite[Theorem~1.2
with Lemma~2.7, and Proposition~2.5]{LSZ}, applied with $q_0=q_1=\beta$,
$a=\ell(0w,10^\infty)$ and $b=10^\infty$, where $w$ is the quasi-greedy expansion
of $t(\beta)$ and $\ell$ is the normalisation of \cite[Lemma~2.7]{LSZ}. Measure
zero also follows from the ergodicity of $T_\beta$ for an absolutely continuous
invariant measure (R\'enyi \cite{Renyi}, Parry \cite{Parry}; recalled, not read).
The entropy form of the formula is also Kuang, Li and Xiao \cite[Theorem~4.3]
{KLX} with lower bound $0^\infty$. The proofs below are elementary and self-contained; the credit for the statements belongs to these authors.

\begin{theorem}[Proposition~8 of \cite{note}]\label{thm:p8}
For $1/\varphi<\delta<2/3$, $S$ has Lebesgue measure zero, and so does
$T_\delta$.
\end{theorem}

\begin{proof}
Fix $x\in S$. Define intervals $I_n\ni x$ and $J_n=[0,b_n]\ni T^nx$ with
$T^n\colon I_n\to J_n$ an increasing affine bijection of slope $\beta^n$:
$I_0=J_0=[0,X]$; if $P\in\{L,R\}$ contains $T^nx$, put $I_{n+1}=(T^n|_{I_n})^{-1}
(J_n\cap P)$ and $J_{n+1}=T(J_n\cap P)$. If $P=L$ then $J_{n+1}=
[0,\beta\min(b_n,\delta X)]$; if $P=R$ then $J_n\cap R=[1,b_n]$ and $J_{n+1}=
[0,\beta(b_n-1)]$. So every $J_n$ starts at $0$, and $|I_n|\le X\beta^{-n}$.
Since $T^n$ maps $S\cap I_n$ into $S\cap J_n$ and multiplies Lebesgue measure by
$\beta^n$, $m(I_n\setminus S)/|I_n|\ge m(J_n\setminus S)/|J_n|$.
If $T^nx\in L$ for all $n\ge N$ then $T^Nx=0$; such points form a countable set.
For every other $x\in S$, $b_n\ge T^nx\ge1$ for infinitely many $n$, and then
$J_n\supset H$ and $m(J_n\setminus S)\ge|H|=1-\delta X>0$, while $|J_n|\le X$. If
$m(S)>0$, a density point $x$ of $S$ that does not reach $0$ gives
$m(I_n\setminus S)/|I_n|\to0$, a contradiction. $T_\delta$ lies in two affine
images of $S$.
\end{proof}

\begin{theorem}[Proposition~9 of \cite{note}]\label{thm:p9}
For $1/\varphi<\delta<2/3$:
\begin{enumerate}
\item $\dimH S=\dimB S=h(\delta)/\log\beta$, which is the unique $s\in(0,1)$ with
$\sum_{n\in A_\delta}\delta^{ns}=1$;
\item $\dimH S<1$;
\item $\delta\mapsto\dimH S$ is strictly increasing and continuous on the window,
with limit $0$ at $1/\varphi$ and $1$ at $2/3$.
\end{enumerate}
The same holds for $T_\delta$.
\end{theorem}

The formula in (1) and the bound (2) are known \cite{LSZ}. The equality
$\dimB=\dimH$ is not stated in the texts read. Item (3) was not found in the
texts read: Lu, Steiner and Zou prove continuity in the symbolic hole for a fixed
base \cite[Theorem~1.4]{LSZ} and in the base for a fixed symbolic hole
\cite[Lemma~3.16]{LSZ}, and they combine the two only for the univoque curve
\cite[Theorem~1.5]{LSZ}.

\begin{proof}
\emph{First returns.} From state $[0,b]$ the $L$-step leads to
$[0,\beta\min(b,\delta X)]$, which is the full state exactly when $b\ge\delta X$;
the $R$-step is possible when $b\ge1$ and leads to $[0,\beta(b-1)]$. A word from
the full state returns to it for the first time after $n$ steps exactly when it
follows the forced path for $n-1$ steps and then takes $L$ at a state $\ge\delta
X$. So there is one first-return word of each length $n\in A_\delta$ and none of
other lengths. Every word splits uniquely into first-return words and a prefix of
the forced path, so $\sum N_nz^n=Q(z)\sum_j G_\delta(z)^j$ with $Q$ having $0$--$1$ coefficients and $q_0=1$, and $\limsup\frac1n\log N_n=h(\delta)$. Every
cylinder contains the survivor $0$, so $N_n$ counts the words of the itinerary
subshift.

\emph{Dimension.} The $N_n$ cylinders have length $\le X\delta^n$, so
$\overline{\dim}_{\mathrm B}S\le h/\log\beta$. For $s<h/\log\beta$,
$G_\delta(\delta^s)>1$, so a finite $F\subset A_\delta$ has $\sum_{n\in
F}\delta^{ns}>1$. The inverse first-return branches of lengths $n\in F$ are
similarities of ratio $\delta^n$ onto pairwise disjoint intervals: for $m>n$ in
$A_\delta$ the forced path takes $R$ at step $n-1$ where the length-$n$ word
takes $L$, and $L$, $R$ are separated by $H$. Their attractor lies in $S$ and,
under the strong separation condition, has dimension $>s$ (the standard self-similar formula). Hence $\dimH S\ge h/\log\beta$.

\emph{Below $1$.} $X\,G_\delta(\delta)$ is the total length of the disjoint
first-return cylinders, none of which meets $H$; so $G_\delta(\delta)\le1-|H|/X<1$, $z^*>\delta$, and $h<\log\beta$.

\emph{Strictly increasing.} In the coding $e=1-a$ the itinerary set is
$\Omega_\delta=\{e:\sum_{i\ge0}e_{k+i}\delta^{i+1}\ge1\ \forall k\}$. The left
side is non-decreasing in $\delta$, so $\Omega_\delta\subset\Omega_{\delta'}$ for
$\delta<\delta'$ and $h$ is non-decreasing. With $h>0$ \cite{v1} and
$\log(1/\delta)$ strictly decreasing, $\dim(\delta)\le h(\delta')/\log(1/\delta)
<h(\delta')/\log(1/\delta')=\dim(\delta')$.

\emph{Continuous.} It suffices that $h$ is. Right continuity:
$\Omega_\delta=\bigcap_{\delta'>\delta}\Omega_{\delta'}$ (closed constraints,
continuous in $\delta$), and word counts of a decreasing intersection of
subshifts are limits of word counts. Left continuity: fix $z\in(z^*(\delta),1)$;
it suffices that $G_{\delta'}(z)>1$ for $\delta'<\delta$ close to $\delta$. If no
$s_k(\delta)$ equals $\delta X$, every finite initial segment of $A_\delta$ is
preserved for $\delta'$ near $\delta$ (all comparisons before it are strict;
$s_k=1$ can only occur after the last element of $A_\delta$), and a finite
segment already has $\sum z^n>1$. If $s_{n^*-1}(\delta)=\delta X$, then for
$\delta'$ near $\delta$ the path repeats the block of length $n^*$ a number of
times that grows as $\delta'\to\delta$; with $P(z)=G_\delta(z)-z^{n^*}$, after
$j$ blocks either $G_{\delta'}(z)\ge P(z)\sum_{i<r}z^{in^*}$ or $G_{\delta'}
(z)\ge P(z)\sum_{i\le j}z^{in^*}+z^{(j+1)n^*}$; the latter exceeds $1$ for all
$j$ because $G_\delta(z)>1$, and the former exceeds $1$ for large $r$ because
$P(z)+z^{n^*}>1$.

\emph{Limits.} At $\delta=1/\varphi$, $X=1$. After an $R$-step the state is at
most $\beta(X-1)\to0$, so returns are separated by $m(\delta)\to\infty$ steps; if
$\dim\ge s_0>0$ along a sequence then, with $z_0=(2/3)^{s_0}$, $1=G_\delta(z)\le
z+z_0^m/(1-z_0^m)$, which forces $z\to1$, impossible. At $\delta=2/3$, $\delta
X\to1$ and $X\to3/2$; the points that fall into $H$ before returning have measure
at most $(1-\delta X)/(1-\delta)\to0$, so $G_\delta(\delta)\to1$, and for
$\eta>0$ one gets $G_\delta(\delta^{1-\eta})>1$ near $2/3$, i.e.\ $\dim>1-\eta$.
\end{proof}

\section{New results along the golden curve}\label{sec:new}

None of Theorems A--D was found in the texts read (Section~\ref{sec:lit}). Their
scale is that of extensions of known theory to the coupled curve, not of new
theorems in dynamics.

We use one more identity. Summing the digit expansion of $X$ along the forced
path,
\[
\text{(F3)}\qquad G_\delta(\delta)=\delta X+\delta^{n^*}(1-s_{n^*-1})\qquad(=\delta X\ \text{if the path never stops}).
\]

\subsection{The lower end}
Put $\varepsilon=\delta-1/\varphi$, $N=N(\delta)=\lceil\log(X/(X-1))/\log\beta\rceil$, let $\zeta_N$ be the root in $(0,1)$ of $z+z^N=1$ and
$\eta_N$ that of $z+z^N/(1-z^{N-1})=1$. $W$ is Lambert's function, $We^W=x$.

\begin{thmA}
\begin{enumerate}
\item If $N\ge3$, then $\min(A_\delta\setminus\{1\})=N$ and consecutive elements
of $A_\delta\setminus\{1\}$ differ by at least $N-1$. Hence
$\log(1/\zeta_N)/\log\beta\le\dim(\delta)\le\log(1/\eta_N)/\log\beta$, with
equality on the left exactly when $A_\delta=\{1,N\}$.
\item $W(N)<N\log(1/\zeta_N)<W(N)/(1-W(N)/N)$ and $N\log(1/\eta_N)=W(N)(1+O(\log
N/N))$.
\item As $\varepsilon\downarrow0$, with $L=\log(1/\varepsilon)$,
$\dim(\delta)=W(L/\log\varphi)/L+O((\log L)^2/L^2)$. In particular
$\dim(\delta)\sim\log\log(1/\varepsilon)/\log(1/\varepsilon)$.
\end{enumerate}
\end{thmA}

\begin{proof}
(1) $N-1$ is the least $k\ge1$ with $s_k=\beta^k(X-1)\ge\delta X$, and
$s_1,\dots,s_{N-2}<\delta X$ are $L$-steps by (F1). If $n\in A_\delta$ is
followed by an $R$-step, then $s_n\le\beta(X-1)=s_1$ by (F2), and the following
$L$-steps satisfy $s_{n+j}\le s_{1+j}<\delta X$ for $j<N-2$. So $z+z^N\le
G_\delta(z)\le z+z^N/(1-z^{N-1})$, and $G_\delta$ is increasing.
(2) With $u=1-\zeta_N=\zeta_N^N$ and $v=Nu$: $\ell:=N\log(1/\zeta_N)=\log N-\log
v$ and $\ell=-N\log(1-u)\ge v$, so $v\le W(N)$ and $\ell\ge W(N)$; the upper
bound follows from $-\log(1-u)\le u/(1-u)$. The same two inequalities treat
$\eta_N$.
(3) $X-1=(\delta^2+\delta-1)/(\delta(1-\delta))=\sqrt5\,\varphi^3\varepsilon(1+O(\varepsilon))$, so $N\log\beta=L+O(1)$
and $N=L/\log\varphi+O(1)$. Combine with (1)--(2) and $W(N)-W(L/\log\varphi)=O(1/N)$.
\end{proof}

At $\delta=1/\varphi+10^{-k}$ for $k=2,\dots,40,60,80$ (41 values), $A_\delta=\{1,N\}$, so the dimension equals the lower bound; for example $\dim=0.1317585615$
at $k=10$ ($N=44$) and $0.0244019292$ at $k=80$ ($N=379$).

\subsection{The upper end}
Let $A^*=\{n\ge1:d_{n-1}=1\}$ for the greedy digits of $X=3/2$ in base $3/2$ at
$\delta=2/3$; equivalently $1=\sum_{n\in A^*}(2/3)^n$ is the greedy $(3/2)$-expansion of $1$, and $A^*=\{1,3,9,12,15,17,27,\dots\}$.

\begin{thmB}
\[
\lim_{\delta\uparrow2/3}\frac{1-\dim(\delta)}{2/3-\delta}=C:=\frac{9}
{M\log(3/2)},\qquad M:=\sum_{n\in
A^*}n\left(\tfrac23\right)^n=\sum_{j\ge0}\left(\tfrac23\right)^jT^j(1),
\]
where $T(y)=\frac32y\bmod1$. Numerically $M=1.9341796243876\ldots$ and
$C=11.4760443557125\ldots$. The leading order is linear, with no logarithmic
factor.
\end{thmB}

\begin{proof}
Put $\varepsilon=2/3-\delta$; then $|H|=1-\delta
X=9\varepsilon/(1+3\varepsilon)$. At $\delta=2/3$ the states are
$s_k=p_k/2^{k+1}$ with $p_0=3$ and $p_{k+1}=3(p_k-d_k2^{k+1})$, so every $p_k$ is
odd and $s_k\notin\{0,1\}$. Hence for each $M_0$ the first $M_0$ states at
$\delta$ follow those at $2/3$ once $\delta$ is close, $n^*(\delta)\to\infty$,
and $A_\delta\cap[1,M_0]=A^*\cap[1,M_0]$. By (F3), $\kappa:=1-G_\delta(\delta)$
satisfies $0\le|H|-\kappa\le\delta^{n^*}|H|$, so $\kappa=9\varepsilon(1+o(1))$.
With $s=\dim(\delta)\to1$, the mean value theorem gives $\kappa=G'_\delta(\xi)
(\delta^s-\delta)$ with $\xi\to2/3$, $G'_\delta(\xi)\to\frac32M$ by a uniform
geometric tail bound, and $\delta^s-\delta=\frac23(1-s)\log\frac32(1+o(1))$. The
second expression for $M$ is the summation identity $\sum_nnd_n\beta^{-n}=\sum_j\beta^{-j}T^j(1)$.
\end{proof}

At $\delta=2/3-10^{-k}$ the ratio $(1-\dim)/(\varepsilon C)$ is $1.00359$
($k=4$), $1.0000695$ ($k=6$) and $1.000000015$ ($k=10$). The mechanism, escape
rate proportional to the invariant density at a small hole, is classical for
small holes away from periodic points (recalled, not read); here the hole shrinks
to the point $1$, whose orbit $1\mapsto0$ is preperiodic.

\subsection{Plateaus of the entropy}
Let $U$ be the set of $\delta$ in the window whose forced path stops at some $k$
with $s_k\in(\delta X,1)$, all earlier comparisons being strict. Let $E$ be the
set where the path never stops and $D$ the set where some $s_j$ equals $1$ or
$\delta X$.

\begin{thmC}
\begin{enumerate}
\item $U$ is open, and $A_\delta$ is a fixed finite set on each component of $U$.
\item $D$ is countable and $E$ is Lebesgue-null; so $U$ is open, dense and of
full measure.
\item $h$ is continuous and non-decreasing, $h(1/\varphi+)=0$, $h(2/3-)=\log(3/2)$, and $h'=0$ almost everywhere: $h$ is a devil's staircase.
\item For $\delta\in U$, $u=1_{A_\delta}$ satisfies $\sigma^ku\prec u$ for all
$k\ge1$; $u$ is the greedy expansion of $1$ in base $e^{h(\delta)}$, a simple
Parry number. Distinct components have distinct $h$, and the non-degenerate
plateaus of $h$ are exactly the closures of the components of $U$.
\item $\dim=h/\log\beta$ is strictly increasing, $\dim'=h/(\delta\log^2\beta)>0$
almost everywhere, and $\dim$ is not absolutely continuous.
\end{enumerate}
\end{thmC}

\begin{proof}[Proof sketch]
On an interval of $\delta$ with fixed digits $d_0,\dots,d_{k-1}$, $s_k=\beta^k(X-\sum_{j<k}d_j\delta^j)$ and $s_k'=\beta^kB_k-k\beta s_k$ with $B_k=X'-\sum_{j<k}jd_j\delta^{j-1}\ge1+\beta^2$ by (F1). So $s_k'>0$ for $k\ge1$,
$s_k'\ge\frac12\beta^k(1+\beta^2)$ and $(s_k-\delta X)'>0$ for $k\ge5$ (Lemma T).
(1) is a finite set of strict inequalities. (2) For fixed words, $s_j-1$ is
strictly increasing and $s_j-\delta X$ is a non-zero rational function, so $D$ is
countable. For $\delta_0\in E\setminus D$, let $J_k$ be the parameter interval of
$\delta$ sharing the first $k$ digits with strict comparisons; $|J_k|\to0$ by
Lemma T. For the infinitely many $k$ with $d_k(\delta_0)=1$, $s_k(J_k)=(0,B)$
with $B>1$, and the subinterval $Z_k$ where $\delta X<s_k<1$ stops at step $k$;
bounded distortion gives $\liminf|Z_k|/|J_k|\ge|H(\delta_0)|/X(\delta_0)>0$,
which contradicts the density theorem if $m(E)>0$. (3) follows from
Theorem~\ref{thm:p9} and (1)--(2). (4) Greedy expansions preserve strict order
and $s_j<X$ for $j\ge1$, which gives $\sigma^ku\prec u$; the link to Parry's
criterion uses \cite[Lemma~2.1]{AKplat}; injectivity of $u\mapsto e^{h}$ and the
null complement of $U$ identify the plateaus. (5) On $U$, $h$ is locally
constant; the singular part of $d\,\dim$ is $(1/\log\beta)\,dh\ne0$.
\end{proof}

The plateau with $A_\delta=\{1,4\}$ is $[0.638413352921706,\,0.645200388386225]$,
on which $h=0.32228461597103$ ($z+z^4=1$) while $\dim$ rises from $0.718152$ to
$0.735483$. A scan of $20{,}000$ parameters found $1{,}133$ distinct finite sets
$A_\delta$, each satisfying $\sigma^ku\prec u$, with $h$ strictly increasing from
one to the next. For a fixed base and a moving hole end, devil's staircases are
known \cite[Theorem~1.4, Corollary~1.5]{SLD}; for the hole at $0$ and fixed
$\beta$ the plateaus are identified in \cite[Theorem~1.4]{AKplat}. The mechanism
along a moving base resembles that for univoque sets \cite{KKL17}.

\subsection{\texorpdfstring{Why $1/\varphi$ appears twice}{Why 1/phi appears
twice}}
In \cite{v1}, $1/\varphi$ is both the threshold for the three-player rotation
(Proposition~1 there) and the lower end of the window. Consider the linear
dilemma with three players in which a cooperator pays $c$ and gives $b$ to each
co-player, with minmax $0$; $a=b-c$, the deviation bound is $c_{\mathrm{inc}}=(1-\delta)c/\delta$, and all-C is worth $W^*=2b-c$.

\begin{thmD}
Let $Q(\delta)=b\delta+b\delta^2-c$, and let $V_j$ be the value of a player in
the rotation whose own defection is $j$ periods away. The rotation is an
equilibrium iff $\Sigma_{\mathrm{rot}}:=V_1-c_{\mathrm{inc}}\ge0$, and the
$(C,D,C)$ branch of the no-randomization recursion is available iff
$\Sigma_{\mathrm{seg}}:=(1-\delta)a+\delta W^*-c_{\mathrm{inc}}\ge0$. For all
$b,c>0$ and $\delta\in(0,1)$,
\[
\Sigma_{\mathrm{seg}}=\frac{Q}{\delta},\qquad
\Sigma_{\mathrm{rot}}=\frac{(1+\delta)Q}{\delta(1+\delta+\delta^2)},\qquad V_0-W^*=-\frac{Q}{1+\delta+\delta^2}.
\]
So both thresholds equal $\delta_3(r)=(\sqrt{1+4r}-1)/2$, $r=c/b$, for every $r$.
\end{thmD}

The identities are polynomial and were verified symbolically. The reason is that
both binding constraints read $(1-\delta)a+\delta W\ge c_{\mathrm{inc}}$, with
continuation $W=W^*$ on the segment and $W=V_0$ in the rotation, and the two
continuations differ by one discounted cycle of stage-payoff differences $(+c,-b,-b)$, i.e.\ by $-Q$. With general $r$, the window is $(\delta_3(r),(1+r)/3)$,
non-empty iff $r\ne2$.
\section{Generalization: exposed edges, the universal window, and dilemma
windows}\label{sec:general}

Let $g$ be a finite stage game in which a pure stage Nash equilibrium gives every
player the pure minmax $m_i$; then grim trigger characterises pure SPE paths
through the incentive constraints with $\underline v_i=m_i$ (textbook argument).
Let $\lambda$ be a linear functional maximised over pure payoff vectors exactly
at two profiles $A\ne B$ with $g(A)\ne g(B)$, and parametrise the edge by
$p(x)=g(A)+x(g(B)-g(A))$. For $a\in\{A,B\}$ put $c_i(a)=m_i+\frac{1-\delta}
{\delta}(d_i(a)-g_i(a))$ and $I_a=\{y\in[0,1]:p_i(y)\ge c_i(a)\ \forall i\}$, a
closed interval.

\begin{proposition}[reduction]\label{prop:red}
A pure SPE payoff on the edge uses only $A$ and $B$, and $p(x)$ is a pure SPE
payoff iff $x$ lies in the survivor set $S$ of the two affine maps
$F_A(x)=x/\delta$ on $\delta I_A$ and $F_B(x)=(x-1+\delta)/\delta$ on $(1-\delta)+\delta I_B$.
\end{proposition}

This is an instance of the framework of Berg and Kitti \cite{BK14} (abstract read
only). In the gap case the further statements ($S$ is an interval or a porous
null set; $\dimH S=h/\log\beta$; the dimension formula) are, in substance, Lu,
Steiner and Zou \cite[Lemma~2.4, Proposition~2.5, Theorem~1.2]{LSZ}, after
reducing the four end-and-middle constraints of $S$ to their two; we do not claim
them.

\begin{proposition}[universal window]\label{prop:H}
Suppose $I_A=I_B=[0,\kappa]$ with $0\le\kappa\le1$. Then $S$ depends only on
$(\delta,\kappa)$: if $\kappa<1-\delta$, $S=\{0,1-\delta\}$; if $\kappa=1-\delta$, $S$ is countably infinite; if $1-\delta<\kappa<(1-\delta)/\delta$, then
$0<\dimH S=\dimB S<1$, $S$ is null, and $\dim S$ is the root $s$ of $\sum_{n\in
A}\delta^{ns}=1$ for the first-return set $A$ of the forced path from the full
state $[0,\kappa]$; if $\kappa\ge(1-\delta)/\delta$, $S=[0,1-\delta+\delta\kappa]$. For fixed $\delta$, $\dim S$ is non-decreasing in
$\kappa$.
\end{proposition}

\begin{proof}[Proof sketch]
$E_A=[0,\delta\kappa]$ and $E_B=[1-\delta,1-\delta+\delta\kappa]$; they overlap
iff $\delta\kappa\ge1-\delta$, and then the union is self-generating. Otherwise
the system is anchored at $0$ ($F_A(0)=0$, $F_B(1-\delta)=0$), every cylinder
image is $[0,s]$, and the argument of Theorem~\ref{thm:p9} applies with $\delta
X\to\delta\kappa$, $1\to1-\delta$, $X\to\kappa$. The constraint sets
$x_{t+1}\le\kappa$ are nested in $\kappa$.
\end{proof}

In the game of Section~\ref{sec:setting}, $\kappa=2-1/\delta$, and $1-\delta<\kappa<(1-\delta)/\delta$ is exactly $1/\varphi<\delta<2/3$.
\begin{proposition}[linear dilemmas]\label{prop:G}
In the $n$-player linear dilemma in which a cooperator pays $r>0$ and gives $1$
to every co-player ($r\ne n-1$), the edges exposed by exactly two pure profiles
are the $n2^{n-1}$ pairs differing in one player's action. On the edge where
player $i$ switches and $k$ others cooperate: if $k=0$, $S=\{1\}$; if $1\le k\le
r$, $S=\emptyset$; if $k>r$, then for $\delta\ge r/k$, $I_A=I_B=[0,\kappa]$ with
$\kappa(\delta)=\min(1,k-r/\delta)$. Hence, with
\[
\theta_k(r)=\frac{\sqrt{(k-1)^2+4r}-(k-1)}{2},\qquad
U_k(r)=\max\!\left(\tfrac12,\tfrac{1+r}{k+1}\right),
\]
$S$ is a fractal of dimension in $(0,1)$ and measure zero exactly for
$\theta_k<\delta<U_k$, and an interval for $\delta\ge U_k$. For $k=2$,
$\theta_2(r)=\delta_3(r)$ for every $r\in(0,2)$; for the main edge of $G_n$
($k=n-1$, $r=1$) the lower end differs from the $n$-player rotation threshold
when $n\ge4$.
\end{proposition}

\begin{proposition}[monotonicity]\label{prop:M}
On such an edge with $r\le k-1$, $\dim S$ is strictly increasing in $\delta$ on
$(\theta_k,U_k)$.
\end{proposition}

\begin{proof}
In $e'=1-e$ the constraint reads $\sum_{i\ge0}\delta^{i+1}e'_{t+1+i}\ge\max(0,(r-(k-1)\delta)/(1-\delta))$; the left side is non-decreasing in $\delta$ and the
right side non-increasing when $r\le k-1$. Conclude as in Theorem~\ref{thm:p9}.
\end{proof}

For $k-1<r<k$ monotonicity was observed numerically (on grids of $599$ points
across each window, none of the $598$ consecutive comparisons decreased) but is
not proved. Continuity and the end limits along general edges are not proved
here. Table~\ref{tab:windows} lists the windows for three players.

\begin{table}[h]
\centering
\begin{tabular}{cccc}
\toprule
$r$ & $k$ & $(\theta_k(r),U_k(r))$ & $\delta_3(r)$ \\
\midrule
$1/4$ & 2 & $(0.2071,\,0.5000)$ & $0.2071$\\
$1/2$ & 2 & $(0.3660,\,0.5000)$ & $0.3660$\\
$3/4$ & 2 & $(0.5000,\,0.5833)$ & $0.5000$\\
$1$ & 2 & $(0.6180,\,0.6667)$ & $0.6180$\\
$5/4$ & 2 & $(0.7247,\,0.7500)$ & $0.7247$\\
$3/2$ & 2 & $(0.8229,\,0.8333)$ & $0.8229$\\
$7/4$ & 2 & $(0.9142,\,0.9167)$ & $0.9142$\\
$1/4$ & 1 & $(0.5000,\,0.6250)$ & --\\
$1/2$ & 1 & $(0.7071,\,0.7500)$ & --\\
$3/4$ & 1 & $(0.8660,\,0.8750)$ & --\\
\bottomrule
\end{tabular}
\caption{Windows on the three-player edges CCC--CCD ($k=2$) and CCD--CDD ($k=1$).
For $k=1$ and $r\ge1$, $S=\emptyset$.}\label{tab:windows}
\end{table}

\section{\texorpdfstring{Joint continuity for the hole at $0$ (conditional)}
{Joint continuity for the hole at 0 (conditional)}}\label{sec:E}

Let $K_\beta(t)=\{x\in[0,1):T_\beta^n(x)\notin(0,t)\ \forall n\ge0\}$. Allaart
and Kong \cite[Remark~1.10, arXiv v2]{AKcrit} withdraw an earlier claim of joint
discontinuity and write: ``We suspect that the function $(\beta,t)\mapsto\dimH
K_\beta(t)$ is jointly continuous, but have not been able to prove this.'' The
same question for all $\beta>1$ is in \cite[Remark~1.2, arXiv v3]{AKgen}.

\begin{thmE}
Assume Lu, Steiner and Zou \cite[Theorem~1.4]{LSZ}: for $q_0,q_1>1$ the map
$(a,b)\mapsto d_{q_0,q_1}(a,b)$ is continuous in the product topology. Then
$(\beta,t)\mapsto\dimH K_\beta(t)$ is jointly continuous on $(1,2]\times[0,1)$.
\end{thmE}

The result is conditional: the proof of \cite[Theorem~1.4]{LSZ} was read but not
re-verified line by line, and its journal version was not checked. It is
restricted to $\beta\le2$, because \cite{LSZ} is binary; for $\beta>2$ a
continuity theorem for lexicographic shifts on larger alphabets would be needed,
and none was found in the texts read.

\begin{proof}
\emph{Inputs.} (I1) $\dimH K_\beta(t)=h(\tilde K_\beta(t))/\log\beta$ for
$\beta\in(1,2]$, $t\in[0,1)$ \cite[Lemma~2.11]{AKcrit}, where $\tilde
K_\beta(t)=\{z:b(t,\beta)\lex\sigma^nz\lex\alpha(\beta)\}$ describes $K_\beta(t)$
up to a countable set (the tails $0^\infty$ and the tails $\alpha(\beta)$); here
$b(t,\beta)$ is the greedy and $\alpha(\beta)$ the quasi-greedy expansion of $1$,
and $h(\emptyset):=0$ ($\tilde K_\beta(t)=\emptyset$ for $t\in[1/\beta,1)$,
$\beta<2$, where $K_\beta(t)$ is countable). (I2) $H(a,b):=h(\Sigma_{a,b})$ is
continuous on $\{0,1\}^\N\times\{0,1\}^\N$: with $q_0=q_1=2$, \cite[Theorem~1.2,
Lemma~2.7]{LSZ} give $d_{2,2}(a,b)=h(\Omega_{a,b})/\log2$, and Komornik, Steiner
and Zou \cite[Theorem~2.6]{KSZ} give $h(\Sigma_{a,b})=h(\Omega_{0b,1a})$ for all
$(a,b)$ (read, and its short proof checked). (I3)
$\sigma^kb(t,\beta)\prec\alpha(\beta)$, and $\alpha$ is increasing in $\beta$
\cite[Lemmas~2.1--2.2]{AKplat}.

Put $G(\beta,t)=H(b(t,\beta),\alpha(\beta))$ and fix $(\beta_0,t_0)$,
$b_0=b(t_0,\beta_0)$, $\alpha_0=\alpha(\beta_0)$, $g_0$ the greedy expansion of
$1$ in base $\beta_0$. Let $(\beta_n,t_n)\to(\beta_0,t_0)$ and pass to a
subsequence with $b(t_n,\beta_n)\to x$, $\alpha(\beta_n)\to y$. Then $x$ is an
expansion of $t_0$ and $y$ of $1$ in base $\beta_0$, so $x\lex b_0$, $y\lex g_0$;
limits of (I3) give $\sigma^kx\lex y\lex g_0$ and $\sigma^ky\lex y$, so all tail
values of $x,y$ are at most $1$ (Lemma 1: if $\pi(g)=1$ and $\sigma^nx\lex g$ for
all $n$ then $\pi_\beta(\sigma^nx)\le1$). Expansions with tail values $\le1$ are
forced except at ties $\beta R=1$, which occur exactly where a greedy expansion
ends; so $q\lex x\lex b_0$ with $q=w^-\alpha_0$ if $b_0=w0^\infty$ (else
$q=b_0$), and $\alpha_0\lex y\lex g_0$ (Lemma 2). Since $H$ decreases in its
first and increases in its second argument, $H(b_0,\alpha_0)\le H(x,y)\le
H(q,g_0)$. The difference $\Sigma_{q,g_0}\setminus\Sigma_{q,\alpha_0}$ consists
of sequences of the form $(A^-)^kg_0$, $g_0=A0^\infty$, hence ending in
$0^\infty$; and $\Sigma_{q,\alpha_0}\setminus\Sigma_{b_0,\alpha_0}$ consists of
sequences ending in $q$. Countably many added points do not change entropy
(variational principle), so $H(q,g_0)=H(b_0,\alpha_0)$. By (I2),
$G(\beta_n,t_n)\to G(\beta_0,t_0)$ along the subsequence, hence along the
sequence.
\end{proof}

\begin{remark}
A second derivation: $f(\beta,t)=\dimH K_\beta(t)$ is non-increasing in $t$,
continuous in $t$ for fixed $\beta$ (Kalle, Kong, Langeveld and Li \cite{KKLL},
as reported in \cite{AKcrit,AKplat}), and the argument above with $t$ fixed gives
continuity in $\beta$, which \cite[Remark~1.10]{AKcrit} calls ``not difficult''
but does not prove. An elementary lemma then gives joint continuity: a function
non-increasing in $t$ and separately continuous in each variable is jointly
continuous. So the open question is equivalent to separate continuity in $\beta$,
which still needs a two-variable input such as (I2), since $b(t,\beta)$ and
$\alpha(\beta)$ both increase with $\beta$. A separate referee pass (also carried
out with Claude Code, see the disclosure) found the proof correct with fixable,
non-mathematical gaps; these are applied above. It is not a substitute for a
specialist's check.
\end{remark}

Numerically, at Allaart and Kong's point $\beta_r=1.80193773580484$ (where
$\alpha(\beta_r)=11(01)^\infty$ and $\tau$ jumps from $0.30797852837$ to
$0.445041867913$), with $t_0=0.376510198141$ in the gap, cylinder-count estimates
of the dimension at $(\beta_r+e,t_0)$, $(\beta_r+e,t_0\mp e)$ agree in all three
directions and decrease slowly: $0.32709354$ at $e=10^{-2}$ and $0.10797978$ at
$e=10^{-9}$. Numerics are consistent with continuity but cannot prove it.

\section{An entropy identity for lexicographic shifts on any finite
alphabet}\label{sec:symbolic}

Let $\mathcal A=\{0,\dots,M\}$, $M\ge1$, and $\Sigma_{a,b}=\{x\in\mathcal
A^\N:a\lex\sigma^nx\lex b\ \forall n\ge0\}$. Call $(a,b)$ \emph{normalized} if
$a,b\in\Sigma_{a,b}$.

\begin{theorem}\label{thm:sym}
Let $(a,b)$ be normalized and $N_n$ the number of words of length $n$ in
$\Sigma_{a,b}$ ($N_0=1$). Then, as power series,
\[
\sum_{n\ge0}N_nz^n=\frac{1}{(1-z)(1-K(z))},\qquad K(z)=\sum_{n\ge1}(b_n-a_n)z^n,
\]
and $h(\Sigma_{a,b})=-\log\lambda$ with $\lambda$ the smallest root of $K=1$ in
$(0,1)$; $h=0$ if there is none.
\end{theorem}

\emph{Credit.} The same generating function, for increasing interval maps whose
cuts all jump from $b$ to $a$, is in Oliveira \cite[Section~10, eq.~(28), and
Theorem~4.2]{Oliveira}; we credit the map-level formula to him. Barnsley, Steiner
and Vince \cite[Lemma~3]{BSV} give a binary symbolic version and trace the idea
to Milnor--Thurston, Glendinning--Hall and Flatto--Lagarias (the last not read).
The entropy statement for $M=1$ and the hypothesis of normalization are in Kuang,
Li and Xiao \cite[Theorem~4.3]{KLX}. What is offered here is a direct automaton
proof for symbolic pairs over any finite alphabet, which avoids realizing each
pair as the kneading pair of a map.

\begin{proof}
States are pairs $s=(L,R)$ of a shift of $a$ and a shift of $b$, starting at
$(a,b)$. From $(L,R)$ the readable letters are $L_1\le c\le R_1$, $d(s)=R_1-L_1$,
and the next state is $(a,b)$ if $L_1<c<R_1$, $(\sigma L,b)$ if $c=L_1<R_1$,
$(a,\sigma R)$ if $L_1<c=R_1$, and $(\sigma L,\sigma R)$ if $L_1=c=R_1$. By
induction the follower set of a readable word ending in $(L,R)$ is
$\Sigma_{a,b}\cap[L,R]$ with $L\in\Sigma_{a,b}$ and $L\lex R$ (normalization is
used exactly here), so $N_n$ counts readable words. For $0<z<1/(M+1)$ put
$\pi_z(x)=\sum_{n\ge1}x_nz^{n-1}$ and $w(L,R)=\pi_z(R)-\pi_z(L)$. A direct check
gives $z\sum_cw(\delta(s,c))=w(s)+d(s)(K(z)-1)$. Summing over words of length $n$
with $\sum d=N_{n+1}-N_n$ and $S_0=w(a,b)=K/z$ gives $(1-z)N(z)=1/(1-K(z))$ for
small $z$, hence as power series. Since $N_n\ge0$, Pringsheim's theorem places
the radius of convergence at the first root of $K=1$, or at $1$ if there is none.
\end{proof}

For $\beta>1$, $M=\lceil\beta\rceil-1$, Kuang, Li and Xiao ask
\cite[Question~4.10]{KLX}: ``Let $\beta>2$ be a real number. Can we evaluate the
topological entropy and the Hausdorff dimension of $K(t)$ with $t\in U$ for
$\beta$-transformations?'' Here $U$ is the bifurcation set, and by
\cite[Lemma~3.1]{KLX} $t\in U$ iff $t\in K(t)$; the proof there does not use
$\beta\le2$. The lemmas of \cite{KLX} on greedy and quasi-greedy expansions used
below are stated there for every $\beta>1$. Let $Q(\beta)$ be the $\beta$-rational numbers (finite greedy expansion).

\begin{corollary}\label{cor:B}
Let $\beta>1$, $t\in U\cap(0,1)$ with $t\notin Q(\beta)$, $a=b(t,\beta)$, and
$b=\max\tilde K_\beta(t)$ with $\tilde K_\beta(t)=\{z:a\lex\sigma^nz\lex\alpha(\beta)\}$. Then $h(\tilde K_\beta(t))=-\log\lambda$
and $\dimH K_\beta(t)=-\log\lambda/\log\beta$, where $\lambda$ is the smallest
root in $(0,1)$ of $\sum_{n\ge1}(b_n-a_n)z^n=1$ (both $0$ if there is none).
Moreover $b=\alpha(\beta)$ exactly when $\sigma^n\alpha(\beta)\succcurlyeq a$ for
all $n\ge1$ (using $\sigma^n\alpha\lex\alpha$, \cite[Lemma~4.6]{KLX}); the
equation is then explicit in the data.
\end{corollary}

\begin{proof}
Since $t\in K(t)$ and $T^nt\ne0$ ($t\notin Q(\beta)$), $T^nt\ge t$ for all $n$,
so $\sigma^na\succcurlyeq a$ because greedy expansions are strictly increasing
\cite[Lemma~2.3]{KLX}; with $\sigma^na\prec\alpha(\beta)$ \cite[Lemma~2.2]{KLX},
$a\in\tilde K_\beta(t)$ is its minimum. $\tilde K_\beta(t)$ is closed and non-empty, so $b$ exists, $\tilde K_\beta(t)=\Sigma_{a,b}$, and $(a,b)$ is
normalized. Theorem~\ref{thm:sym} gives $h$. The dimension formula $\dimH
K_\beta(t)=h(\tilde K_\beta(t))/\log\beta$ for all $\beta>1$ is \cite[Lemma~6.2]
{AKgen}, stated there as deducible from Raith \cite{Raith89} (not read).
\end{proof}

For $t\in U\cap Q(\beta)$ the statement fails as written: such $t$ (the $\beta$-rational Lyndon numbers, \cite[Remark~3.5]{KLX}) have $T^mt=0$, so
$a=b(t,\beta)=w0^\infty\notin\tilde K_\beta(t)$. For example, with
$\alpha(\beta)=(220)^\infty$ and $t=1/\beta$ the equation with $a=b(t,\beta)$
gives $0.76449$, while the true entropy is $\log\varphi=0.481212$. The fix is as
follows.

\begin{proposition}\label{prop:rat}
Let $t\in U\cap Q(\beta)$ with greedy expansion $w0^\infty$. Then $\tilde
K_\beta(t)=\{z:w^\infty\lex\sigma^nz\lex\alpha(\beta)\}$. If
$\sigma^nw^\infty\lex\alpha(\beta)$ for all $n$, Corollary~\ref{cor:B} holds with
$a=w^\infty$. Otherwise $\tilde K_\beta(t)$ may be empty, and the case is not
covered here.
\end{proposition}

\begin{proof}
If $w0^\infty\lex y\prec w^\infty$ for a tail $y$ of an element of $\tilde
K_\beta(t)$, then $y=wy'$ with $y'$ a tail in the same range; iterating,
$y=w^\infty$, a contradiction. A Lyndon word gives $\sigma^nw^\infty\succcurlyeq
w^\infty$, so under the stated condition $w^\infty=\min\tilde K_\beta(t)$ and the
proof of Corollary~\ref{cor:B} applies.
\end{proof}

In the example above $a=w^\infty$ gives $0.481212$, as it should. The explicit
evaluation of $b$ when $b\ne\alpha(\beta)$ by an iteration of Kuang, Li and
Xiao's step over larger alphabets agreed with brute force in $150$ of $150$
random cases, but it is not proved.

\section{Results on the Trinity-Infinity framework and the Series II
examples}\label{sec:trinity}

This part is separate from the golden-window results above. It checks the three
frozen
Trinity-Infinity papers \cite{SeriesI,SeriesII,SeriesIII}, whose game is the
stage game $G_3$ of
Section~\ref{sec:setting}, and treats the examples of Series~II exhaustively
where a proof was found.
The same status discipline applies: Table~\ref{ti:tab:status} separates known
results, results not
found in the texts consulted, and results that are proved only at listed
parameter values.
Corrections to the frozen papers are kept apart, in the paragraph so named; the
papers themselves
are not changed. The literature search for this part was limited to bibliographic
records
(Section~\ref{sec:lit}).

% Trinity-Infinity contributions, part 1: inventory of the printed claims.
\subsection{The Trinity-Infinity papers, claim by claim}\label{ti:sec:inventory}

The three Trinity-Infinity papers \cite{SeriesI,SeriesII,SeriesIII} are frozen.
They are not changed here. This section lists what Series~II prints, together
with the key claims
of Series~I and~III, and records for each claim whether it is correct and what
the strongest
correct statement is. Corrections already recorded in the series' errata
\cite{errata} are named by their
entry (E1--E8, N1--N11). The new statements are proved in
Sections~\ref{ti:sec:game}--\ref{ti:sec:rotation}.

The operator of the series is $f(x)=DQx+(I-D)p$ on $[0,1]^n$, with $Q$ the cyclic
shift
$(Qx)_i=x_{i-1}$ and $D=\operatorname{diag}(a)$, $a_i\in(0,1)$. It is the
Friedkin--Johnsen
model \cite{FJ90,FJ99} with a cyclic influence matrix. The game of
Series~I and~II is the three-player dilemma $G_3$ with stage payoffs
$\pi_C(k)=k+1$ and
$\pi_D(k)=k+2$, where $k$ is the number of co-players who cooperate.

\begin{table}[ht]\centering\small
\begin{tabular}
{@{}p{0.07\linewidth}p{0.36\linewidth}p{0.12\linewidth}p{0.34\linewidth}@{}}
\toprule
where & printed claim & verdict & strongest correct statement \\
\midrule
II \S3.1 & $\|f(x)-f(y)\|\le\max_i a_i\|x-y\|$, ``with the bound tight'' &
correct &
     $\|(DQ)^k\|_2=\max_i\prod_{j<k}a_{i-j}$ for every $k$ (Prop.~\ref{ti:prop:R1})
\\
II \S3.1 & fixed point reached ``at geometric rate $\max_i(a_i)^n$'' & a bound,
not the rate &
     the rate is $\rho(DQ)=(\prod_i a_i)^{1/n}$, attained exactly in a weighted norm
(Prop.~\ref{ti:prop:R1}; N9) \\
II \S3.1 & $T^*=(0.754190,0.527933,0.508380)$; sampled ratio $0.699973$ & correct
& recomputed \\
II \S3.2 & $V(x_{n+1})\le\max_i(a_i)^2V(x_n)$ & correct &
$V_W(f(x))=\rho^2V_W(x)$ exactly (Prop.~\ref{ti:prop:R1}) \\
II \S3.2 & per-step contraction ``is what stability actually requires'' &
incorrect & sufficient, not necessary (N11) \\
II \S4 & minmax payoff 2; eight extreme points; hull volume $4.00$ & correct &
     the hull is $\{4\le v_i+v_j\le 6\}$, an affine image of the action cube
(\eqref{ti:eq:coords}) \\
II \S4 & payoffs with all coordinates strictly above 2 are sustainable as
$\delta\to1$ & correct &
     sufficient, not necessary: exactly the points with two coordinates equal to 2
fail (Thm.~\ref{ti:thm:R3}) \\
II \S4 & $(2,4,2)$ is ``eventually sustainable'' & incorrect &
     never sustainable; nor is any point of $((2,2,2),(2,4,2)]$
(Thm.~\ref{ti:thm:R3}, E7) \\
II \S4 & a case-by-case characterization is ``beyond this paper's scope'' & --- &
     given here on the three 2-faces for all $\delta$ (Thm.~\ref{ti:thm:R2}) and for
the whole set when $\tfrac12\le\delta\le1/\sqrt2$ (Thm.~\ref{ti:thm:R8}) \\
II \S6 & $K_\infty=[[8,-4,-4],\dots]$ & correct & $K_\infty=12(I-J/3)$ exactly \\
II \S7 & a companion script is distributed & incorrect & no such file exists (E3)
\\
I \S3 & grim trigger sustains $(3,3,3)$ iff $\delta\ge\frac12$ & correct &
     $(3,3,3)$ is an equilibrium payoff under any strategies iff $\delta\ge\frac12$
(Prop.~\ref{ti:prop:R4}); the source is \cite{Friedman71} (E5) \\
III \S3.1 & the argument works for every $n\ge2$ & correct & the anisotropic rate
is $(\prod a_i)^{1/n}$; the operator is not written down (N7) \\
\bottomrule
\end{tabular}
\caption{Claims of the Trinity-Infinity papers, checked. ``II \S4'' is Series~II,
Section~4.}
\label{ti:tab:inventory}
\end{table}

Every number in Table~\ref{ti:tab:inventory} was recomputed from its definition.
No error was found
in the frozen papers beyond the entries already in the errata. Two printed
sentences are corrected
in a stronger form than before. The Series~II example $(2,4,2)$ is not an
isolated failure: it is
the far end of a segment of failures (Theorem~\ref{ti:thm:R3}). And the condition
``strictly above
2'' in the same paragraph is sufficient but not necessary.

% Trinity-Infinity contributions, part 2: the Series II game.
\subsection{The equilibrium payoffs of the Series~II game}\label{ti:sec:game}

\paragraph{Setting.} The stage game is $G_3$. It is repeated for ever with common
discount factor
$\delta\in(0,1)$ and perfect monitoring; payoffs are normalised as $(1-\delta)\sum_t\delta^tu_t$.
Defection is dominant, all-D is the unique stage equilibrium, and it gives each
player the minmax
payoff~2. All-D for ever is therefore the harshest punishment \cite{Abreu88}, and
a
cooperator's one-shot incentive constraint is
\begin{equation}\label{ti:eq:ic}
     \mathbb E[w_i]\;\ge\;c:=2+\frac{1-\delta}{\delta},
\end{equation}
where $w$ is the continuation payoff; a defector's constraint is void. Necessity
statements below
allow mixed actions and a public randomization device. Sufficiency statements use
pure actions
and the device. $E(\delta)$ denotes the set of subgame-perfect equilibrium
payoffs with pure
actions and the device; it is convex and is the largest bounded self-generating
set
\cite{APS90}.

\paragraph{Cooperation coordinates.} Let $x_i\in[0,1]$ be the discounted
frequency with which
player $i$ cooperates. Then
\begin{equation}\label{ti:eq:coords}
  v_i \;=\; 2+\varphi_i(x),\qquad \varphi_i(x)=\sum_{j\ne i}x_j-x_i .
\end{equation}
So the payoff polytope $F$ is the affine image of the cube $[0,1]^3$; its six
facets
$v_i+v_j\in\{4,6\}$ are the cube faces $x_k\in\{0,1\}$. Individual rationality is
$\varphi_i(x)\ge0$, and \eqref{ti:eq:ic} reads $\mathbb
E[\varphi_i(y)]\ge\varepsilon:=(1-\delta)/\delta$
for the continuation $y$. For $\delta<\frac12$, $\varepsilon>1\ge\varphi_i$ and
nobody can ever
cooperate, so $E(\delta)=\{(2,2,2)\}$.

\subsubsection{A payoff-gap bound}

\begin{proposition}\label{ti:prop:R9}
In every Nash or subgame-perfect equilibrium of the repeated $G_3$, with mixed
actions and public
randomization allowed, $|v_i-v_j|\le2\delta$ for all $i,j$; equivalently $|x_i-x_j|\le\delta$.
For $\delta\ge\frac12$ the bound is attained by $(3+\delta,3-\delta,3-\delta)$.
\end{proposition}

\begin{proof}
$v_i-v_j=2(x_j-x_i)$. Condition on player $j$'s action in period~0. If $j$
cooperates,
\eqref{ti:eq:ic} gives $\mathbb E[y_i+y_k-y_j]\ge\varepsilon$, hence $\mathbb
E[y_j-y_i]\le1-\varepsilon$,
and the contribution to $x_j-x_i$ is at most $(1-\delta)+\delta(1-\varepsilon)=\delta$. If $j$
defects it is at most $\delta$. The attaining point is generated in
Theorem~\ref{ti:thm:R8}.
\end{proof}

On the segment $(2+t,4-t,2+t)$ the payoff gap is $2-2t$, so
Proposition~\ref{ti:prop:R9} gives
$t\ge1-\delta$: the exact threshold found for that segment with public
randomization in the
\cite[Proposition~4]{v1}. The point $(2,4,2)$ has gap $2>2\delta$ and is never
sustainable.

\subsubsection{The face that contains the Series~II example}

The facet $v_2+v_3=6$ of $F$ is the face $x_1=1$: player~1 cooperates in every
period. Its
vertices are $(3,3,3)$, $(2,2,4)$, $(2,4,2)$ and $(1,3,3)$, so it contains the
example $(2,4,2)$.

\begin{theorem}\label{ti:thm:R2}
$E(\delta)\cap\{v_2+v_3=6\}$ is empty for $\delta<\frac12$. For
$\delta\ge\frac12$ it is
\[
     P(\delta)=\bigl\{(1,x_2,x_3):\ x_2\ge1-\delta,\ x_3\ge1-\delta,\
x_2+x_3\ge1\bigr\},
\]
the pentagon with vertices $(x_2,x_3)=(1,1),(1,1-\delta),(\delta,1-\delta),(1-\delta,\delta),(1-\delta,1)$,
that is, the payoffs $(3,3,3)$, $(3-\delta,3-\delta,3+\delta)$, $(2,4-2\delta,2+2\delta)$,
$(2,2+2\delta,4-2\delta)$ and $(3-\delta,3+\delta,3-\delta)$. The necessity part
holds for all
equilibria with mixed actions and public randomization.
\end{theorem}

\begin{proof}
Necessity. On the face player~1 cooperates with probability one at every on-path
history, so all
continuations stay on the face. Constraint \eqref{ti:eq:ic} for player~1 gives
$\mathbb E[y_2+y_3]\ge1+\varepsilon$; as $y_2+y_3\le2$, this needs
$\delta\ge\frac12$. As $y_3\le1$,
$\mathbb E[y_2]\ge\varepsilon$, so $x_2\ge\delta\varepsilon=1-\delta$; likewise
$x_3$. Finally
$x_2+x_3\ge1$ is player~1's individual rationality.

Sufficiency. Let $T'=\{y\in[0,1]^2: y_2+y_3\ge1+\varepsilon\}$. Since
$\varepsilon\ge1-\delta$,
$T'\subset P(\delta)$. A continuation in $T'$ satisfies player~1's constraint,
and also those of
players 2 and~3: $\varphi_2(y)=1+y_3-y_2\ge y_3\ge\varepsilon$, and likewise
$\varphi_3$. Using
$\delta\varepsilon=1-\delta$, the vertices of $P(\delta)$ are generated from
$T'$:
\[
\begin{array}{ll}
(1,1)=(1-\delta)(1,1)+\delta(1,1) & \text{CCC},\\
(1,1-\delta)=(1-\delta)(1,0)+\delta(1,\varepsilon) & \text{CCD},\\
(\delta,1-\delta)=\delta(1,\varepsilon),\quad (1-\delta,\delta)=\delta(\varepsilon,1) & \text{CDD},\\
(1-\delta,1)=(1-\delta)(0,1)+\delta(\varepsilon,1) & \text{CDC}.
\end{array}
\]
With the device, $P(\delta)$ is self-generating, so $P(\delta)\subset E(\delta)$.
\end{proof}

So a point of the face is an equilibrium payoff exactly when
$\delta\ge\max(\frac12,1-x_2,1-x_3)$
and $x_2+x_3\ge1$. Only player~1's constraint binds on this face. Propositions~3
and~4 of \cite{v1} are the corner $(x_2,x_3)=(0,1)$ and the edge $x_3=1$.

\subsubsection{Which payoffs are ever sustainable}

\begin{theorem}\label{ti:thm:R3}
Let $v\in F$ with $v\ge2$.
\begin{enumerate}
\item If two coordinates of $v$ equal~2 and $v$ is an equilibrium payoff (Nash or
subgame-perfect,
     mixed actions and public randomization allowed) for some $\delta<1$, then $v=
(2,2,2)$.
\item Otherwise $v\in E(\delta)$ for all $\delta$ close enough to~1. If $v=
(2,2+\alpha,2+\beta)$ with
     $\alpha,\beta>0$, this holds for every
$\delta\ge\max(\alpha,\beta)/(\alpha+\beta)$.
\end{enumerate}
The feasible individually rational payoffs that are never sustainable are exactly
the points of
the three half-open segments $((2,2,2),(2,4,2)]$, $((2,2,2),(4,2,2)]$ and
$((2,2,2),(2,2,4)]$.
\end{theorem}

\begin{proof}
(1) Let $v_1=v_2=2$. Player~1 may play D in period~0; the others' period-0
actions do not depend on
it, and every continuation is worth at least~2 to player~1. Hence
$2\ge(1-\delta)(2+\mathbb E[\#\text{co-players cooperating}])+2\delta$, so
players 2 and~3 defect in
period~0 with probability one. The same argument for player~2 makes players 1
and~3 defect. The
period-0 profile is DDD, so $\mathbb E[w_1]=\mathbb E[w_2]=2$ with $w_1,w_2\ge2$;
every on-path
continuation again has two coordinates equal to~2, and by induction the path is
DDD for ever.

(2) One coordinate equal to~2. Put $s=2\beta/(\alpha+\beta)\in(0,2)$. The point
$u=(2,4-s,2+s)$ lies on the face of Theorem~\ref{ti:thm:R2} with $(x_2,x_3)=
(s/2,1-s/2)$, so
$u\in E(\delta)$ iff $\delta\ge\max(s/2,1-s/2)=\max(\alpha,\beta)/(\alpha+\beta)$. Moreover
$v=\mu(2,2,2)+(1-\mu)u$ with $\mu=1-(\alpha+\beta)/2\in[0,1)$, and $E(\delta)$ is
convex and
contains $(2,2,2)$.

No coordinate equal to~2. In cooperation coordinates the feasible individually
rational set is
$K=\operatorname{co}\{0,(1,1,0),(1,0,1),(0,1,1),(1,1,1)\}$. Let
$K(\delta)=\operatorname{co}(\{0\}\cup P_1(\delta)\cup P_2(\delta)\cup
P_3(\delta))$, where $P_i$ is the
pentagon of Theorem~\ref{ti:thm:R2} on the face $x_i=1$. Then $K(\delta)\subset
E(\delta)$, and
$K(\delta)$ increases with $\delta$ to a set whose closure is $K$; the only
points of $K$ it misses
for every $\delta<1$ lie on the three edges from $0$ to $(1,1,0)$, $(1,0,1)$,
$(0,1,1)$, where two of
the $\varphi_i$ vanish. A point with all $\varphi_i>0$ is either interior to $K$,
hence in $K(\delta)$
for $\delta$ near~1, or on a face $x_i=1$ away from those edges, hence in
$P_i(\delta)$ for $\delta$
near~1.
\end{proof}

The bound in (2) is exact on the edge $\alpha+\beta=2$ but not inside the
triangle: numerically
$(2,2.15,2.05)\in E(0.74)$ while the bound is $0.75$.

\subsubsection{The whole set for $\frac12\le\delta\le1/\sqrt2$}

Write $e=1-\delta$ and let $P_{23}(\delta)$ be the convex hull, in cooperation
coordinates, of the
23 points
\[
0,\quad (1,1,1),\quad \sigma(e,1,1),\quad \sigma(\delta,1,e),\quad \sigma(1-e^2,\delta e,\delta),\quad
\sigma(\delta^2+e,\ \delta^2+\tfrac e2,\ \tfrac e2),
\]
where $\sigma$ runs over the coordinate permutations (3, 6, 6 and 6 distinct
points). In payoffs the
four families are the permutations of $(3+\delta,3-\delta,3-\delta)$, $(2,4-2\delta,2+2\delta)$,
$(2,2+2\delta,2+2\delta e)$ and $(2,3-\delta,3-\delta+2\delta^2)$.

\begin{theorem}\label{ti:thm:R8}
\begin{enumerate}
\item For every $\delta\in[\frac12,1/\sqrt2]$, $P_{23}(\delta)$ is self-generating; hence
     $P_{23}(\delta)\subset E(\delta)$.
\item For $\delta\in\{\frac{51}{100},\frac{11}{20},\frac35,\frac58,\frac{13}
{20},\frac23,\frac{69}{100},\frac7{10},\frac{707}{1000}\}$,
     $E(\delta)=P_{23}(\delta)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) With $\varepsilon=e/\delta$, each vertex $x$ is $(1-\delta)a+\delta y$ with
$y\in P_{23}(\delta)$ and
$\varphi_i(y)\ge\varepsilon$ for every cooperator $i$ of $a$ (permutations act on
$a$ and $y$ alike):
\[
\begin{array}{lll}
x=0 & \text{DDD} & y=0,\\
x=(1,1,1) & \text{CCC} & y=(1,1,1),\ \varphi_i=1\ge\varepsilon,\\
x=(e,1,1) & \text{DCC} & y=(\varepsilon,1,1),\ \varphi_2=\varphi_3=\varepsilon,\\
x=(\delta,1,e) & \text{DCD} & y=(1,1,\varepsilon),\ \varphi_2=\varepsilon,\\
x=(1-e^2,\delta e,\delta) & \text{CDD} & y=(1-e\varepsilon,e,1),\
\varphi_1=e(1+\varepsilon)=\varepsilon,\\
x=(\delta^2+e,\delta^2+\frac e2,\frac e2) & \text{CDD} & y=
(\delta,\delta+\frac\varepsilon2,\frac\varepsilon2),\ \varphi_1=\varepsilon.
\end{array}
\]
The first four continuations are vertices or lie on a segment from a vertex to
$(1,1,1)$. The fifth
lies in the pentagon of Theorem~\ref{ti:thm:R2} on the face $x_3=1$, whose five
vertices are among
the 23. The sixth equals $\lambda(\delta,1-e^2,\delta e)+(1-\lambda)(\delta,1,e)$
with
$\lambda=(2\delta-1)/(2\delta e)$, and $\lambda\in[0,1]$ iff $\delta\le1/\sqrt2$.

(2) Computer-assisted and exact. Let $M_k=\sup_{E(\delta)}\lambda_k\cdot x$ for
the 24 facet normals
$\lambda_k$ of $P_{23}(\delta)$, enumerated in rational arithmetic, and $h_k$ the
facet values. Twelve
facets hold for $E(\delta)$ already: $\varphi_i\ge0$, $x_i\le1$ and $x_j-x_i\le\delta$
(Proposition~\ref{ti:prop:R9}). For each of the other twelve, $E=B(E)$ bounds
$M_k$ by
$\max_a[(1-\delta)\lambda_k\cdot a+\delta\,s_{k,a}(M)]$, where $s_{k,a}(M)$ is
the value of a linear
programme whose right-hand side contains the $M_j$. A dual-feasible vector of
each programme bounds
$s_{k,a}$ for every right-hand side. The dual vectors were computed in floating
point, rationalised,
and checked exactly: they are dual feasible, they reproduce $h_k$ at $M=h$, and
their entries on the
twelve unknown facets have row sums equal to~1. With $\eta_j=M_j-h_j\ge0$ this
gives
$\max_k \eta_k\le\delta\max_j \eta_j$, so $\eta=0$ and $E(\delta)\subset P_{23}
(\delta)$.

\end{proof}
\begin{remark}\label{ti:rem:R8}
For $\delta>1/\sqrt2$ the decomposition used for the sixth family fails
($\lambda<0$), and a
numerical generation test, which tries every profile with a linear-programming
membership test,
generates every vertex at $\delta\le0.7071$ and finds no decomposition for the
six vertices of that
family at $\delta=0.7072$ and $0.71$ ($1/\sqrt2=0.70711$). We do not claim a
proof that
$P_{23}(\delta)$ fails to be self-generating for every $\delta>1/\sqrt2$.
\end{remark}

The threshold $1/\sqrt2$ is where $X=(2\delta-1)/(\delta(1-\delta))$, the
constant of the golden
window (Section~\ref{sec:setting}), reaches~2. For $\delta$ in
$[\frac12,1/\sqrt2]$ outside the nine listed
values, equality in (2) is supported by an independent computation of $E(\delta)$
(the APS iteration
from $F$, which reproduces the 23 vertices and the volume to ten digits at
$\delta=0.505,0.55,0.62,0.66,0.69$), but is not proved. Above $1/\sqrt2$ the
computed sets have more
vertices (29 at $\delta=0.71$--$0.75$, 47 at $0.8$, 83 at $0.9$), and no closed
form is known.

\begin{proposition}\label{ti:prop:R4}
$(3,3,3)$ is an equilibrium payoff of the repeated $G_3$, under any strategies,
iff $\delta\ge\frac12$.
\end{proposition}

\begin{proof}
Payoff sum~9 forces CCC in every period; then \eqref{ti:eq:ic} with $w=(3,3,3)$
reads $c\le3$, that
is $\delta\ge\frac12$. Grim trigger attains it.
\end{proof}

This is Series~I's threshold $\delta^*=\frac12$ in its strongest form: no
strategy, mixed or
correlated, sustains full cooperation below it. It is the textbook Nash-reversion
computation
\cite{Friedman71}.

% Trinity-Infinity contributions, part 3: the operator.
\subsection{The operator: sharp rates and switching}\label{ti:sec:operator}

The results of this section are elementary. They are included because each is the
strongest
correct form of a sentence printed in the series or in its companion pages
\cite{roadmap}, and because two of
those sentences understate what is decidable.
\begin{proposition}\label{ti:prop:R1}
Let $n\ge2$, $a_i\in(0,1)$, indices mod $n$, and $\rho=(\prod_ia_i)^{1/n}$.
\begin{enumerate}
\item $(DQ)^k$ is monomial with $((DQ)^k)_{i,i-k}=a_ia_{i-1}\cdots a_{i-k+1}$.
Hence, for every
  $p\in[1,\infty]$ and every $k\ge1$, $\|(DQ)^k\|_p=\max_i\prod_{j=0}^{k-1}a_{i-j}$, and this is the
  exact worst-case error factor after $k$ steps.
\item $(DQ)^n=(\prod_ia_i)\,I$; so $\rho(DQ)=\rho$.
\item With $w_0=1$, $w_i=\rho^{-i}\prod_{j=1}^ia_j$ and $W=\operatorname{diag}
(w)$,
  $W^{-1}DQW=\rho Q$. In the norm $\|x\|_W=\|W^{-1}x\|_2$, $\|f(x)-f(y)\|_W=\rho\|x-y\|_W$ exactly,
  and $V_W(x)=\|x-T^*\|_W^2$ satisfies $V_W(f(x))=\rho^2V_W(x)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $(DQx)_i=a_ix_{i-1}$; iterate. A monomial matrix has $p$-norm equal to its
largest entry in
absolute value. (2) Take $k=n$. (3) The $(i,i-1)$ entry of $W^{-1}DQW$ is
$a_iw_{i-1}/w_i=\rho$ for
$1\le i\le n-1$, and for $i=0$ because $w_n=\rho^{-n}\prod a=1=w_0$.
\end{proof}

For Series~II's $a=(0.5,0.7,0.3)$, $\|
(DQ)^k\|_2=0.7,\,0.35,\,0.105,\,0.0735,\dots$ and
$\rho=0.105^{1/3}=0.4718$. Part~(3) is the extremal norm of the single operator;
the diagonal
similarity of a weighted cycle is textbook \cite{HJ13}.

\paragraph{Switching between the two directions.} The companion pages of the
series also iterate
the forward step $DQ$ and the backward step $DQ^{\mathsf T}$ in arbitrary order.

\begin{proposition}\label{ti:prop:R6}
For $n\ge3$ and $a_i>0$, the joint spectral radius of $\{DQ,DQ^{\mathsf T}\}$ is
$\max_i\sqrt{a_ia_{i+1}}$.
\end{proposition}

\begin{proof}
A product of $k$ factors is monomial, with entries $a_{i_1}\cdots a_{i_k}$ along
walks with steps
$\pm1$ on the $n$-cycle, and its norm is its largest entry. The joint spectral
radius is therefore
the largest mean of $\log a$ over closed walks, which is attained on a simple
cycle. The simple
cycles are the back-and-forth pairs $(i,i+1)$ and the two full cycles, and the
mean over a full
cycle is the average of the pair means.
\end{proof}

For $a=(0.5,0.7,0.3)$ this is $\sqrt{0.35}=0.591608$, which is where the
companion page's numerical
bounds meet. The reduction to a maximum cycle mean is standard max-plus algebra
(recalled, not read).

\paragraph{The golden example.} The companion page \cite{roadmap} takes the pair
$S=\bigl[\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr]$, $S^{\mathsf T}$ at
$\gamma=1/\phi$
($\phi$ the golden ratio). It notes that the joint spectral radius is then pinned
at exactly~1, so
that neither of its two tests (a lower bound above~1, or a common quadratic
Lyapunov function with
constant below~1) settles whether trajectories converge, and it places the
example next to the
undecidability of ``joint spectral radius $\le1$'' \cite{BT00}. For this pair the
behaviour is
decided.

\begin{theorem}\label{ti:thm:R5}
\begin{enumerate}
\item $\|S\|_2=\|S^{\mathsf T}\|_2=\phi$ and $\rho(SS^{\mathsf T})=\phi^2$. Hence
the joint spectral
  radius of $\{\gamma S,\gamma S^{\mathsf T}\}$ is $\gamma\phi$, and the
Euclidean norm is extremal.
\item At $\gamma=1/\phi$ every product has $\|\cdot\|_2\le1$: the switched system
  $x_{k+1}=\gamma A_{\sigma_k}x_k$ is bounded, and it is not asymptotically
stable.
\item At $\gamma=1/\phi$, $x_k\to0$ for every $x_0$ iff the switching word has
infinitely many
  positions with $\sigma_k=\sigma_{k+1}$; this equivalence is covered by
\cite[Theorem~6]{Pro21} (see the
  remark below). Explicitly, $\|x_N\|_2\le q^m\|x_0\|_2$, where $m$ is the
  number of disjoint repeated pairs among the first $N$ letters and $q=
(1+\sqrt2)/\phi^2=0.92215\ldots$
\end{enumerate}
\end{theorem}

\begin{proof}
(1) $S^{\mathsf T}S$ and $SS^{\mathsf T}$ have eigenvalues $\phi^{\pm2}$. So the
joint spectral
radius is at most $\max\|\cdot\|_2=\phi$ and at least $\rho(SS^{\mathsf
T})^{1/2}=\phi$. (2)
Submultiplicativity. (3) $\|S^2\|_2=\|(S^{\mathsf T})^2\|_2=1+\sqrt2$, so each
repeated pair multiplies
the norm by at most $q$ and every other step by at most~1. If the word alternates
from some $N$ on,
$(\gamma^2SS^{\mathsf T})^k$ and $(\gamma^2S^{\mathsf T}S)^k$ are symmetric with
eigenvalues $1$ and
$\phi^{-4}$ and converge to non-zero projections; the first $N$ factors are
invertible, so some $x_0$
does not tend to~0.
\end{proof}

That the joint spectral radius of this pair is $\phi$ is known (recalled, not
read).

\begin{remark}\label{ti:rem:Protasov}
The qualitative part of (3) is a case of a theorem of Protasov \cite[Theorem~6
and Remark~5]{Pro21}: for an irreducible family normalised to joint spectral
radius~$1$, with finitely many dominant products whose leading eigenvalues are
unique and simple, every trajectory tends to zero except along switching laws
that are eventually periodic with a dominant product as period. The family $\{\gamma S,\gamma S^{\mathsf T}\}$ at $\gamma=1/\phi$ satisfies these hypotheses.
It is irreducible, since the only invariant line of $S$ is spanned by $e_1$ and
that of $S^{\mathsf T}$ by $e_2$. By the bound in (3), a product whose powers
contain repeated pairs has spectral radius below~$1$, so the dominant products
are the alternating products $\gamma^2SS^{\mathsf T}$ and $\gamma^2S^{\mathsf
T}S$, whose eigenvalues are $1$ and $\phi^{-4}$. What (3) adds to Protasov's
classification for this pair is the explicit bound $\|x_N\|_2\le q^m\|x_0\|_2$
and its elementary proof; we did not find this bound in the texts consulted.
\end{remark}

Under fair i.i.d.\ switching, repeats occur almost surely, so $x_k\to0$ almost
surely at $\gamma=1/\phi$.

% Trinity-Infinity contributions, part 4: rotation thresholds for many players.
\subsection{Rotation thresholds for many players}\label{ti:sec:rotation}

In the linear dilemma with $n$ players, benefit $b$ to each co-player and cost
$c$, put $r=c/b$ and
$m=n-2$. The rotation, in which one player defects each period and the role
passes round, is a
subgame-perfect path exactly when $\delta\ge\delta_n(r)$, the root in $(0,1)$ of
\[
     g(\delta)=m\delta-r+(1+r)h(\delta),\qquad h(\delta)=\frac{\delta^{n-1}(1-\delta)}{1-\delta^n},
\]
and $r/m-(1+r)r^{n-1}/m^n<\delta_n(r)<r/m$ (\cite[Propositions~2 and~7]{v1}).

\begin{proposition}\label{ti:prop:R7}
For fixed $r>0$, as $n\to\infty$,
\[
     \delta_n(r)=\frac rm-\frac{(1+r)(m-r)\,r^{n-1}}
{m^{n+1}}\Bigl(1+O\bigl(n(r/m)^{n-1}\bigr)\Bigr).
\]
For $r=1$ the correction is $2(m-1)/m^{n+1}$, so the lower bound $1/m-2/m^n$ is
sharp up to the
factor $(m-1)/m$.
\end{proposition}

\begin{proof}
Let $\delta_0=r/m$ and $\eta=\delta_0-\delta_n(r)\in(0,(1+r)r^{n-1}/m^n)$. From
$g(\delta_n)=0$,
$m\eta=(1+r)h(\delta_n)$, and $h(\delta_0)=(r/m)^{n-1}(1-r/m)/(1-(r/m)^n)$. The
logarithmic derivative
of $h$ is $O(n/\delta)$ near $\delta_0$, so $h(\delta_n)=h(\delta_0)
(1+O(n\eta/\delta_0))$, and
$n\eta/\delta_0=O(n(r/m)^{n-1})$; the factor $1/(1-(r/m)^n)$ is absorbed in the
same error.
\end{proof}

Numerically (200-digit bisection), the relative error of the correction term is
$1.1\times10^{-7}$ at
$n=10$ and $5\times10^{-23}$ at $n=20$ for $r=1$; a separate bisection on
directly summed payoffs
agrees to nine digits for $n\le10$.

% Trinity-Infinity contributions, part 5: status, corrections, open problems.
\subsection{What is known, what is new, and what is open}\label{ti:sec:status}

\begin{table}[ht]\centering\small
\begin{tabular}{@{}p{0.2\linewidth}p{0.5\linewidth}p{0.22\linewidth}@{}}
\toprule
result & content & status \\
\midrule
Prop.~\ref{ti:prop:R1} & exact $k$-step norms; extremal weighted norm of the
operator & known (elementary) \\
Prop.~\ref{ti:prop:R6} & switching forward and backward:
$\max_i\sqrt{a_ia_{i+1}}$ & known in principle (max-plus) \\
Thm.~\ref{ti:thm:R5} & the golden pair: radius exactly 1, bounded, convergence
iff infinitely many repeats & radius known; (3) qualitative part covered by
\cite[Thm.~6]{Pro21}; explicit bound not found \\
Prop.~\ref{ti:prop:R7} & first-order size of the rotation threshold's gap &
elementary; not found \\
Prop.~\ref{ti:prop:R9} & $|v_i-v_j|\le2\delta$ in every equilibrium, attained &
not found \\
Thm.~\ref{ti:thm:R2} & exact equilibrium set on the face containing $(2,4,2)$ &
not found \\
Thm.~\ref{ti:thm:R3} & the never-sustainable set: three half-open segments & not
found \\
Thm.~\ref{ti:thm:R8} & the whole set for $\frac12\le\delta\le1/\sqrt2$ & (1)
proved; (2) proved at nine values of $\delta$ (computer-assisted, exact),
numerical elsewhere; failure above $1/\sqrt2$ numerical only \\
Prop.~\ref{ti:prop:R4} & $(3,3,3)$ iff $\delta\ge\frac12$, any strategies & known
\\
\bottomrule
\end{tabular}
\caption{Status of the results. ``Not found'' means not found in the texts
consulted; the
literature search for these results was limited to bibliographic records, and
four records whose
full texts were not read are the first to check.}
\label{ti:tab:status}
\end{table}

Each result was checked three ways: by its proof, by an independent computation
that does not use
the formula (an outer approximation of $E(\delta)$ by the self-generation
operator, brute-force
enumeration of matrix products, or direct summation of payoffs), and by exact
rational arithmetic or
a special case already proved in \cite{v1} or \cite{note}.

\paragraph{Corrections to the frozen papers.} None of the papers is changed. Two
printed claims of
Series~II, Section~4, are corrected in a stronger form than in the existing
errata. The example
$(2,4,2)$ is not sustainable for any $\delta<1$, and neither is any point of the
half-open segment
from $(2,2,2)$ to it. And the condition that all coordinates exceed~2 is
sufficient but not
necessary: $(2,3,3)$, for example, is sustainable for every $\delta\ge\frac12$.
Series~II's
convergence rate $\max_i a_i$ is the one-step constant; the rate is
$(\prod_ia_i)^{1/n}$, and
Proposition~\ref{ti:prop:R1} gives the exact error factor for every number of
steps.

\paragraph{Open.}
\begin{enumerate}
\item The equilibrium set $E(\delta)$ for $1/\sqrt2<\delta<1$, and a proof of
  Theorem~\ref{ti:thm:R8}(2) for every $\delta\in[\frac12,1/\sqrt2]$. The
certificate's multipliers
  have row sums exactly~1 at every value tried, which suggests a uniform proof.
\item The exact threshold for payoffs $(2,2+\alpha,2+\beta)$ with
$\alpha+\beta<2$.
\item Without public randomization, the pure-strategy payoffs on the face of
  Theorem~\ref{ti:thm:R2}: a survivor set of four similarities of ratio $\delta$
in the plane, whose
  projection to $x_2+x_3$ is governed by the same constant $X$ as the golden
window. Its dimension,
  and the $\delta$ at which it acquires positive area, are not known.
\end{enumerate}

\section{Status of each result}\label{sec:status}

\begin{table}[h]
\centering\small
\begin{tabular}{p{4.2cm}p{3.6cm}p{6.2cm}}
\toprule
Result & Status & Source or comment\\
\midrule
Reduction to $T_\beta$ with hole $(t(\beta),1)$ & new (not found in texts read) &
elementary; the game form is the contribution\\
Thm~\ref{thm:p8} (measure zero) & known & \cite[Prop.~2.5]{LSZ}; R\'enyi--Parry
ergodicity\\
Thm~\ref{thm:p9}(1) formula, (2) $\dim<1$ & known & \cite[Thm.~1.2, Lemma~2.7,
Prop.~2.5]{LSZ}; entropy also \cite[Thm.~4.3]{KLX}\\
Thm~\ref{thm:p9}(1) $\dimB=\dimH$ & not found in texts read & standard methods\\
Thm~\ref{thm:p9}(3) monotone, continuous, limits & new (not found in texts read)
& along the coupled curve\\
Theorem A (lower-end rate) & new (not found in texts read) & \\
Theorem B (upper-end constant $C$) & new (not found in texts read) & mechanism
classical (recalled)\\
Theorem C (staircase, plateaus) & new along the curve & fixed-$\beta$ analogues
\cite{SLD,AKplat}\\
Theorem D (thresholds coincide) & new (application) & identity inside the model\\
Prop.~\ref{prop:red} (edge reduction) & instance of known framework & \cite{BK14}
(abstract)\\
Props.~\ref{prop:H}, \ref{prop:G}, \ref{prop:M} & new (not found in texts read) &
application\\
Theorem E (joint continuity, $\beta\le2$) & conditional & on \cite[Thm.~1.4]
{LSZ}; open in \cite{AKcrit,AKgen}\\
Thm~\ref{thm:sym} (symbolic identity) & known at map level & \cite{Oliveira};
symbolic proof offered here\\
Cor.~\ref{cor:B}, Prop.~\ref{prop:rat} & not found in texts read & uses
\cite[Lemma~6.2]{AKgen} (from Raith)\\
Section~\ref{sec:trinity} & see Table~\ref{ti:tab:status} & Trinity-Infinity
papers and the Series~II game\\
\bottomrule
\end{tabular}
\caption{Known, new (not found in the texts read), and conditional.}
\end{table}

\section{Numerics}\label{sec:numerics}

Every number in this paper, other than those quoted from the Trinity-Infinity
papers (which the scripts print next to the recomputed values), is produced by
the scripts in the repository \url{https://github.com/cpsbvbng26-dotcom/golden-window-resolution} (exact rationals with Python \texttt{fractions}; roots with
\texttt{mpmath} at 30 to 250 digits). Each result was checked in three ways: its
proof was re-derived; the formula was evaluated at high precision or in exact
arithmetic; and the result was compared with a computation that does not use the
formula (counting of cylinders or words, direct simulation of discounted sums,
exact backward iteration, or brute-force search, depending on the result). The
three checks for each result are listed in the repository's README.

\begin{table}[h]
\centering
\begin{tabular}{cccccc}
\toprule
$\delta$ & renewal root & LSZ root & word counts & $A_\delta$\\
\midrule
0.6181 & 0.272410 & 0.272410 & 0.2722 & $\{1,16\}$\\
0.62 & 0.404196 & 0.404196 & 0.4042 & $\{1,9\}$\\
0.63 & 0.608610 & 0.608610 & 0.6086 & $\{1,5\}$\\
0.64 & 0.722146 & 0.722146 & 0.7221 & $\{1,4\}$\\
0.65 & 0.825510 & 0.825510 & 0.8255 & $\{1,4,8\}$\\
0.66 & 0.919930 & 0.919930 & 0.9199 & $\{1,3\}$\\
0.6666 & 0.999233 & 0.999233 & 0.9992 & $\{1,3,9,12,15,19,\dots\}$\\
\bottomrule
\end{tabular}
\caption{$\dimH S$ by the renewal equation of Theorem~\ref{thm:p9}, by the root
of \cite[Theorem~1.2]{LSZ}, and by growth of exact word counts (depth 110 to
120).}
\end{table}

\section{Literature, and how each item was read}\label{sec:lit}

The search was run on 18 November 2026 on Crossref and on DataCite's arXiv
records; OpenAlex search was unavailable (rate limit). Full texts were read only
where arXiv versions were reachable.
\begin{itemize}
\item Read in full or in the sections used: Lu--Steiner--Zou \cite{LSZ} (arXiv
v2: Sections 1--3; proofs of Section 3 not re-verified line by line); Allaart--Kong \cite{AKcrit} (arXiv v2: Proposition~1.9, Remark~1.10, Lemmas 2.10--2.11);
Allaart--Kong \cite{AKplat} (arXiv v3: Section 1, Lemmas 2.1--2.2); Allaart--Kong
\cite{AKgen} (arXiv v3: Remark~1.2, Theorem~1.3, Lemma~6.2); Komornik--Steiner--Zou \cite{KSZ} (arXiv v4: Theorems 2.5--2.6 and proof); Kuang--Li--Xiao
\cite{KLX} (arXiv v1: Introduction, Section 3, Theorems 1.1, 1.2, 4.3,
Question~4.10); Sun--Li--Ding \cite{SLD} (arXiv v1: Introduction, statements of
Theorems 1.1, 1.3, 1.4, Corollary~1.5, Remark~1.2); Sun--Li \cite{SL} (arXiv:
Theorem~1.1); Oliveira \cite{Oliveira} (arXiv v1: Sections 4 and 10); Barnsley--Steiner--Vince \cite{BSV} (arXiv v3: Lemma~3 and its attribution).
\item Abstract only: Hofbauer--Raith \cite{HR92}, Komornik--Kong--Li
\cite{KKL17}, Allaart--Kong \cite{AK19}, Kalle--Kong--Langeveld--Li \cite{KKLL},
Berg--Kitti \cite{BK14}, Mailath--Obara--Sekiguchi \cite{MOS02}.
\item Recalled, not read: R\'enyi \cite{Renyi}, Parry \cite{Parry}, Raith
\cite{Raith89}, Abreu--Pearce--Stacchetti \cite{APS90}, Mailath--Samuelson
\cite{MS06}; Flatto--Lagarias, Milnor--Thurston, Glendinning--Hall and Labarca--Moreira are mentioned only as attributed by others and are not listed.
\end{itemize}
For Section~\ref{sec:trinity}, the arXiv API was rate-limited and no full text
was read. Four bibliographic records found on Crossref, on the joint spectral
radius of pairs of $2\times2$ matrices and on the lowest equilibrium payoff and
the limit equilibrium set of repeated games, are the first places to check before
any novelty claim for Theorems~\ref{ti:thm:R2} and~\ref{ti:thm:R3}; their
contents are unknown here. Protasov \cite{Pro21} (arXiv v1: Theorem~6, Remark~5)
was read for this revision, after the moderators of Hexagon pointed to it; it
covers the qualitative part of Theorem~\ref{ti:thm:R5}(3)
(Remark~\ref{ti:rem:Protasov}). Abreu \cite{Abreu88}, Friedman \cite{Friedman71},
Blondel--Tsitsiklis \cite{BT00}, Horn--Johnson \cite{HJ13} and Friedkin--Johnsen
\cite{FJ99} are recalled, not read.
The full texts of Berg--Kitti and of Mailath--Obara--Sekiguchi were not
reachable. Whether they contain an exact dimension or measure-zero statement for
this edge is unverified.

\section*{Disclosure of the use of a language model}
Claude Code (Anthropic) was used for this work: to search and read the
literature, to draft and check the proofs, to write and run the verification
scripts, and to draft the text. The text is primarily AI-generated. The human
author is Takuya Nemoto, who understands some parts of the work in full and not
all of it. Every claim was re-derived and re-checked by computation as described
in Section~\ref{sec:numerics}. The revision of 21 December 2026, made in
response to the moderators of Hexagon, was drafted with Claude Code. Muse (Meta)
made the second round of those corrections: the notation $K=\delta S$ and the two
copies in the abstract and at the opening of Section~1, and the condition $t\in U$
in the abstract; it also edited the submission metadata. The first version on
Hexagon named only Claude Code; this version adds Muse, and changes nothing else.
The author is responsible for the content. Neither Claude nor Muse is an author.

\section*{Version note}
The version of 18 November 2026 is frozen on Figshare (DOI
10.6084/m9.figshare.35050300) and is not changed. This revision, made in response
to the moderators of Hexagon, differs from it in three points and nowhere else.
\begin{enumerate}
\item The relation between the payoff set $T_\delta$ and the survivor set $S$ is
stated as the paper proves it: $T_\delta$ contains one scaled copy of $S$ and is
contained in the union of two (abstract, Section~1, Section~2.1). The two holes
of Section~2.2 are shown to give survivor sets that differ by an affine copy of a
part of $K$, not the same set. No statement about measure or dimension changes.
\item The qualitative part of Theorem~\ref{ti:thm:R5}(3) is credited to Protasov
\cite[Theorem~6]{Pro21}; the explicit bound and its elementary proof are
presented as a complement (abstract, Theorem~\ref{ti:thm:R5},
Remark~\ref{ti:rem:Protasov}, the status table, Section~\ref{sec:lit}, the
bibliography).
\item The disclosure states that the text is primarily AI-generated and names the
human author.
\end{enumerate}

\section*{Licence}
This paper is distributed under the Creative Commons Attribution 4.0
International licence (CC BY 4.0). The scripts are under the MIT licence.

\end{document}